\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=25mm,bottom=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newcommand{\paperauthor}{Hugejile Liang}
\hypersetup{pdfauthor={\paperauthor},pdftitle={Additive Bases of Order Two with Prescribed Local Occupancies}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\NN}{\mathbb N_0}
\newcommand{\fl}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\cl}[1]{\left\lceil #1\right\rceil}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Additive Bases of Order Two with\\[3pt] Prescribed Local Occupancies\par}
\medskip
{\large \paperauthor\par}
\end{center}
\begin{abstract}
We prescribe the numbers of elements of an additive basis of order two in the intervals between consecutive squares. For $t=4,8,16,\ldots$, group the intervals whose indices lie in $[\fl{t/\sqrt3},\fl{2t/\sqrt3})$. In each group of length $L$, any ordering of threes and fours is realizable provided that at least $\fl{(2\sqrt3-3)L}$ entries are fours. A more general sufficient condition allows other occupancies. In particular, a single basis with at most four elements per interval can have runs of consecutive two-element intervals whose length is asymptotic to $2-\sqrt3$ times their starting index. The proof assigns missing residue classes to intervals by Hall's theorem. A counting argument shows that the leading coefficient of the cumulative count at group endpoints is sharp under the two requirements of this construction.
\end{abstract}

\section{The local prescription problem}
Write $\NN=\{0,1,2,\ldots\}$. We call $A\subseteq\NN$ a basis of order two if every $n\in\NN$ can be written as $n=x+y$ with $x,y\in A$, allowing $x=y$. For $k\in\NN$ put
\[
 I_k=[k^2,(k+1)^2)\cap\NN,\qquad c_k(A)=\card{A\cap I_k}.
\]
We ask which integer sequences $(c_k)$ can be realized as $(c_k(A))$ by a basis. This question also describes a binary sequence. If $u_i=\mathbf1_A(i)$, then the first $n+1$ terms overlap their reversal at a pair of ones precisely when $\sum_{i=0}^n u_i u_{n-i}>0$.

The scale of the intervals comes from a counting constraint. Put $A(X)=\card{A\cap[0,X)}$. For positive integral $X$, the $X$ targets below $X$ require at least $X$ unordered pairs, so $A(X)(A(X)+1)\ge 2X$. Bounded occupancies, on the other hand, imply $A(X)=O(\sqrt X)$. The problem therefore concerns bases at the smallest possible order of growth.

Schmitt developed a construction using progressions and complete residue systems in his dissertation \cite[\S 4.3]{thesis} and in \cite[Theorems 1--4]{schmitt}. In particular, he obtained a basis with $A(X)\sim 2\sqrt3\sqrt X$ and established a lower bound for a specified class of bases. We use the same progression and residue principle. Our question concerns the placement of the representatives when the final number of points in every $I_k$ is fixed in advance. An asymptotic formula for $A(X)$ alone leaves these local counts undetermined.

Set $D=2\sqrt3$. For $t=2^j$, $j\ge2$, write
\begin{equation}\label{eq:scales}
 a_t=\fl{t/\sqrt3},\qquad b_t=\fl{2t/\sqrt3},\qquad L_t=b_t-a_t.
\end{equation}
Since $b_t=a_{2t}$, the groups $[a_t,b_t)$ partition the indices $k\ge2$. We use half-open intervals throughout. We fix $c_0=1$ and $c_1=3$ throughout.

\begin{theorem}\label{thm:34}
Let $c_k\in\{3,4\}$ for $k\ge2$. Suppose that for every $t$ the group $[a_t,b_t)$ contains at least $\fl{(D-3)L_t}$ indices with $c_k=4$. Then there exists a basis $A$ with $c_k(A)=c_k$ for every $k$. The locations of the four-element intervals within each group are arbitrary.
\end{theorem}

For example, the group $[18,36)$ requires at least eight fours. All eight may come first, all eight may come last, or they may be interspersed with the ten threes. Only the counts are prescribed. The choice of positions inside each interval matters. Indeed, in all sufficiently large intervals we could choose only even elements. The finitely many odd elements would then yield only $O(\sqrt X)$ odd sums below $X$.

\section{A sufficient condition for general occupancies}
Fix a group and abbreviate $a=a_t$, $b=b_t$ and $L=L_t$. The number of multiples of $t$ in $I_k$ is
\[
 m_k=\cl{(k+1)^2/t}-\cl{k^2/t}.
\]
We reserve up to $p_k$ additional places for residue representatives, where
\[
 p_k=\begin{cases}
 2 & k=4,\\
 3 & 2\le k<18,\ k\ne4,\\
 4 & k\ge18.
 \end{cases}
\]
The cap applies only to places counted in the sufficient condition. The actual occupancy may be larger.

\begin{theorem}\label{thm:general}
Suppose that $m_k\le c_k\le 2k+1$ for every $k\ge2$ and that each group satisfies
\begin{equation}\label{eq:quota}
 \sum_{k=a}^{b-1}\min\{c_k,m_k+p_k\}\ \ge\ \fl{DL}.
\end{equation}
Then a basis $A$ exists with $c_k(A)=c_k$ for every $k$. The choices in a group can be made without knowing any subsequent occupancies.
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{thm:34}]
Each interval in the group has length between $2a+1>t$ and $2b-1<3t$. Hence $1\le m_k\le3$. In the exceptional interval $I_4=[16,25)$ the multiples of $8$ are $16$ and $24$, so $m_4+p_4=4$. In every other interval $m_k+p_k\ge4$ as well. Thus the left side of \eqref{eq:quota} equals $3L$ plus the number of fours. Subtracting $3L$ proves the assertion.
\end{proof}

\section{Proof of Theorem~\ref{thm:general}}
\subsection{One step of the construction}
Begin with $0,1,2,3$. At the start of the $t$-group, suppose that the selected points below $a^2$ satisfy the following three conditions.
\begin{enumerate}
\item Their sums cover $[0,a^2)\cap\NN$.
\item They include all nonnegative multiples of $t/2$ below $a^2$.
\item They represent every residue class modulo $t$.
\end{enumerate}
These conditions hold for $t=4$. Insert all multiples of $t$ in $[a^2,b^2)$. Every nonnegative multiple of $t$ below $b^2$ is now present. Given $a^2\le n<b^2$, choose a previously selected $x<a^2$ congruent to $n$ modulo $t$. Then $n-x$ is one of these multiples. This proves coverage through $b^2-1$ before we use any of the remaining places.

Let $R$ be the set of residue classes modulo $2t$ still missing after this insertion. It suffices to supply one representative of each class in $R$. Write
\[
 d_k=\min\{c_k-m_k,p_k\},\quad S=\sum_{k=a}^{b-1}d_k,\quad
 M=\sum_{k=a}^{b-1}m_k=\cl{b^2/t}-\cl{a^2/t}.
\]
By \eqref{eq:quota}, $S\ge\fl{DL}-M$. Each class modulo $t$ has two lifts modulo $2t$, at least one of which is already represented. For the zero class both $0$ and $t$ are present. Thus $|R|\le t-1$.

\subsection{The total number of places}
\begin{lemma}\label{lem:round}
For every group, $\fl{DL}-M\ge t-1$.
\end{lemma}
\begin{proof}
Put $u=t/\sqrt3-a$, $e=b-2a=\fl{2u}$ and $V=(b^2-a^2)/t$. Direct expansion gives
\[
 DL-V=t+\frac{2e}{\sqrt3}-\frac{3u^2-4eu+e^2}{t}.
\]
When $e=1$, we have $1/2\le u<1$, whence $(3u-1)(u-1)\le0$. When $e=0$, we have $3u^2<3/4$. In either case $DL>V+t-1/t$. Since $tV$ is integral, $V\ge\cl V-1+1/t$. It follows that $DL>\cl V+t-1$. Now $M\le\cl V$ by subadditivity of the ceiling function, giving the claim.
\end{proof}

\subsection{Assigning the missing classes}
Make a bipartite graph with left vertex set $R$. On the right, introduce $d_k$ distinct slots for $I_k$. A class is adjacent to every slot of $I_k$ if it occurs anywhere in $I_k$. Each representative of a missing class is still available. Distinct classes cannot use the same integer, so a matching saturating $R$ gives the required points. We verify Hall's condition \cite{hall}.

For a nonempty $T\subseteq R$ write $h=|T|$. Call an interval avoiding if it contains no member of any class in $T$. If there is none, then $|N(T)|=S\ge h$ by Lemma~\ref{lem:round}. Otherwise an avoiding interval has length at most $2t-h$, since $2t$ consecutive integers contain every class and a shorter interval has distinct residues. Consequently
\[
 k\le t-1-\fl{h/2}.
\]
Moreover, consecutive intervals cannot both be avoiding, since their combined length is $4k+4\ge4a+4>2t$. Set $q=t-a$ and $s=q-\fl{h/2}$. All avoiding intervals lie among the first $s$ intervals, with $s\ge1$, and there are at most $\cl{s/2}$ of them.

For $t\ge32$ each avoiding interval costs at most four slots. Since $h\le 2q-2s+1$,
\begin{equation}\label{eq:loss}
 h+4\cl{s/2}\le 2q+3\le t-1\le S.
\end{equation}
Indeed, the middle inequality is $2a\ge t+4$. It is an equality for $t=32$, and for $t\ge64$ it follows from $2a>2t/\sqrt3-2$. This gives $|N(T)|\ge h$.

For the three initial groups the relevant parameters are as follows.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$t$ & $a$ & $b$ & $M$ & $\fl{DL}$ & $\fl{DL}-M$\\
\midrule
4 & 2 & 4 & 3 & 6 & 3\\
8 & 4 & 9 & 9 & 17 & 8\\
16 & 9 & 18 & 15 & 31 & 16\\
\bottomrule
\end{tabular}
\end{center}
\noindent\textit{The group $t=4$.} The missing classes are $5,6,7$ modulo $8$. Each occurs in both $I_2$ and $I_3$. Hence all three have access to all $S\ge3$ slots.

\smallskip\noindent\textit{The group $t=8$.} The numbers $0,4,8,12$ are present, so both lifts of each of the classes $0,4$ modulo $8$ are represented. Hence $h\le6$. For $h=1,2$ at most two intervals avoid $T$, costing at most six slots. For $h=3$ the only possible pair of avoiding indices is $4,6$, costing at most $2+3=5$ slots. For $h=4,5$ only indices $4,5$ are possible, and at most one of them can avoid $T$. For $h=6$ only $I_4$ can avoid $T$, costing at most two slots. In each case at least $h$ of the eight guaranteed slots remain adjacent to $T$.

\smallskip\noindent\textit{The group $t=16$.} Here $q=7$ and the cap is three. If $s\ge1$, then $h+3\cl{s/2}\le 2q+2=16\le S$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:general}]
Hall's theorem gives the desired matching. Select one representative for each matched class in its assigned interval. Fill all remaining places arbitrarily up to $c_k$, which is possible since $c_k\le |I_k|$. The three conditions at the start of the proof now hold with $2t$ in place of $t$, since $a_{2t}=b_t$. No later step alters a completed interval. Taking the union over all steps proves the theorem.
\end{proof}

\subsection{Why \texorpdfstring{$I_4$}{I4} needs a separate cap}
A total count without the special cap at $k=4$ can overstate the number of usable slots. Take $(c_2,c_3)=(5,1)$. The rule on multiples forces the points below $16$ to be $0,1,2,3,4,5,6,7,8,12$. For the next group choose
\[
 (c_4,\ldots,c_8)=(5,3,3,2,4),\qquad (m_4,\ldots,m_8)=(2,1,2,1,3).
\]
The quotas sum to $17$, but the six missing classes modulo $16$ are $9,10,11,13,14,15$. None occurs in $I_4=[16,25)$, and the other intervals have only five free places in total. With $p_4=2$ the left side of \eqref{eq:quota} is $16$, so the theorem excludes this case. This example concerns the residue assignment under the stated rules. It leaves open whether a different method can realize these quotas.

\section{Balanced counts and long sparse runs}
The same theorem gives two different types of local behavior. In the first, every consecutive string of intervals has nearly the same average occupancy. In the second, the average along the ends of the groups conceals substantial oscillation inside them.

\begin{corollary}\label{cor:balanced}
There is a basis with
\[
 c_k(A)=\fl{D(k+1)}-\fl{Dk}\qquad(k\ge1).
\]
For all integers $1\le u<v$, the number of its points in $[u^2,v^2)$ differs from $D(v-u)$ by less than one. In particular, $A(X)=D\sqrt X+O(1)$.
\end{corollary}
\begin{proof}
The prescribed values are threes and fours, with $c_1=3$. Their sum over a group is $\fl{Db}-\fl{Da}\ge\fl{DL}$, so Theorem~\ref{thm:34} applies. Telescoping gives the discrepancy bound and $A(K^2)=\fl{DK}-2$ for $K\ge1$. Passing from $K^2$ to any $X$ with $K^2\le X<(K+1)^2$ adds at most four points.
\end{proof}

\begin{corollary}\label{cor:runs}
There is a basis $A$ with $c_k(A)\le4$ for every $k$ such that, for each $t\ge16$ in \eqref{eq:scales}, the first $q_t$ intervals of the group contain exactly two elements each, where
\begin{equation}\label{eq:length}
 q_t=\fl{\frac{4L_t-\fl{DL_t}}{2}},\qquad
 \lim_{t\to\infty}\frac{q_t}{a_t}=2-\sqrt3.
\end{equation}
The basis may be chosen to satisfy
\[
 \liminf_{X\to\infty}\frac{A(X)}{\sqrt X}=\frac{4}{3-\sqrt3},\qquad
 \limsup_{X\to\infty}\frac{A(X)}{\sqrt X}=2\sqrt3.
\]
\end{corollary}
\begin{proof}
Use the balanced pattern of Corollary~\ref{cor:balanced} in the first two groups. For each subsequent group prescribe two points in its first $q_t$ intervals and four in the rest. Since $q_t\le L/2$, we have $a+q_t\le(a+b)/2\le\sqrt3t/2<t$. Each two-point interval thus has length less than $2t$ and contains at most two forced multiples. All prescribed places count in \eqref{eq:quota}, and $4L-2q_t$ is either $\fl{DL}$ or $\fl{DL}+1$. Theorem~\ref{thm:general} applies. The ratio in \eqref{eq:length} follows from $L/a\to1$.

Each group contributes $DL+O(1)$ elements. Summing over the preceding groups gives $A(a^2)=Da+O(\log a)$. At the end of the run the ratio is
\[
 \frac{A((a+q_t)^2)}{a+q_t}
 =\frac{Da+2q_t+O(\log a)}{a+q_t}
 \longrightarrow \frac{4}{3-\sqrt3}.
\]
At square endpoints, each step updates the ratio $A(k^2)/k$ by taking a weighted average with the next occupancy. For all sufficiently large groups the ratio starts between two and four, so it decreases during the twos and increases during the fours. At both group endpoints it tends to $D$. The change between a square endpoint and any point in its interval is $O(1/k)$ in the normalized count. This proves both limits.
\end{proof}

For example, $t=2048$ gives $a=1182$, $b=2364$ and $q_t=317$. The two-point run occupies exactly the indices $1182$ through $1498$. The next $865$ intervals each contain four elements. The length of the run grows proportionally to its starting index along the infinite construction.

\section{A limitation of the construction}
The coefficient $D$ has a direct counting explanation under the two rules used in our proof. We give the argument separately to specify its scope.

\begin{proposition}\label{prop:bound}
Suppose that for each $t$ in \eqref{eq:scales}, $A$ contains every multiple of $t$ in $[a_t^2,b_t^2)$ and $A\cap[0,b_t^2)$ represents every residue modulo $2t$. Then
\[
 A(b_t^2)\ge D b_t-O(\sqrt t).
\]
Consequently, if $c_k(A)\le4$ for all $k$, at least $(D-3)b_t-O(\sqrt t)$ of the first $b_t$ intervals have occupancy four.
\end{proposition}
\begin{proof}
Let $d$ be the smallest power of two at least $\sqrt t$, and take $t\ge16$. At scale $s$ the forced multiples number $(b_s^2-a_s^2)/s+O(1)=s+O(1)$. The scales $d,2d,\ldots,t$ have disjoint ranges. Together they supply at least $2t-d-O(\log t)$ points, all divisible by $d$. These represent at most $2t/d$ classes modulo $2t$. The remaining classes require at least $2t-2t/d$ further points. Adding, and using $d<2\sqrt t$ and $Db_t=4t+O(1)$, proves the first assertion. If $f$ intervals have occupancy four, then $A(b_t^2)\le3b_t+f$, proving the second.
\end{proof}

Choosing exactly $\fl{(D-3)L_t}$ fours in each group in Theorem~\ref{thm:34} gives $A(b_t^2)=Db_t+O(\log t)$. Thus the leading coefficient in Proposition~\ref{prop:bound} is attained. This conclusion concerns the two stated rules. Our argument leaves open whether a basis exists with at most three points in every $I_k$. An affirmative construction would have to dispense with at least one of the two rules.

\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.

\end{document}